\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Words of length 2n with the same factors of length n}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\file}[1]{\texttt{#1}}

\title[Words with the same factors]{Words of length $2n$ with the same factors of length $n$}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $F_n(x)$ be the set of the factors of length $n$ of a word $x$. Tan and Shallit conjectured in 2013 that two different
binary words of length $2n$ with the same set $F_n$ have the same least period and conjugate roots, and they described the
form of these words if the period is greater than $n+1$. We prove this for every alphabet, after a correction of the
printed period. The core is a theorem of Karhum\"aki, Saarela and Zamboni, also from 2013, on pairs of words of length $2n$ that
contain every word of length at most $n$ equally often. We add the short step from sets to numbers of occurrences and the
statement on periods and roots, which follows from known properties of Sturmian words. This gives the number of different
sets $F_n(x)$ of the words $x$ of length $2n$ over $q$ letters, which Tan had asked for: it is
$q^{2n}-\sum_{k=1}^{n+1}(k-1)L_q(k)-q(q-1)c(n)$, where $L_q(k)$ is the number of Lyndon words of length $k$ and
$2c(n)=\varphi(1)+\cdots+\varphi(n)-\varphi(n+1)$ with Euler's function $\varphi$.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The question}

For a word $x$ let $|x|$ be its length and $x^R$ its reversal. It is a \emph{palindrome} if $x^R=x$. The \emph{factors} of
$x$ are its pieces of consecutive letters. A \emph{period} of $x=x_1x_2\cdots x_m$ is an integer $p$ with $1\le p\le m$ such
that $x_i=x_{i+p}$ for $1\le i\le m-p$. Let $\pi(x)$ be the least period of $x$. The prefix of length $\pi(x)$ is the
\emph{root} of $x$. Two words are \emph{conjugate} if they have the forms $fg$ and $gf$, and \emph{root-conjugate} if their
roots are conjugate.

For $n\ge1$ let $F_n(x)$ be the set of the factors of length $n$ of $x$, and let $T_q(t,n)$ be the number of different sets
$F_n(x)$ of the words $x$ of length $t$ over an alphabet with $q$ letters. Tan and Shallit \cite{TS} introduced this number
for $q=2$. With the help of a theorem of Carpi and de Luca \cite{CL} they proved for $n\le t<2n$ that two different words $x$
and $y$ of length $t$, over any alphabet, have the same set $F_n$ if and only if $\pi(x)=\pi(y)\le t-n+1$ and $x$ and $y$ are
root-conjugate. This gives
\begin{equation}\label{eq:TS}
  T_q(t,n)=q^t-\sum_{k=1}^{t-n+1}(k-1)\,L_q(k)\qquad(n\le t<2n),
\end{equation}
where $L_q(k)=\frac1k\sum_{d\mid k}\mu(k/d)\,q^d$ is the number of Lyndon words of length $k$ over $q$ letters
\cite[Theorem 15, Corollary 19]{TS}. For $t=2n+1$ there is no such description: the words $0^{n+1}10^{n-1}$ and $0^n10^n$ have
the same set $F_n$, but the least periods $n+2$ and $n+1$ \cite[Section 7]{TS}. The case $t=2n$ was left open.

\begin{conjecture}[Tan and Shallit {\cite[Section 7, Problem 3]{TS}}]\label{conj:TS}
Let $x$ and $y$ be different binary words of length $2n$ with $F_n(x)=F_n(y)$. Then $\pi(x)=\pi(y)$, and $x$ and $y$ are
root-conjugate. If $\pi(x)>n+1$, then there are nonempty words $u$ and $v$ such that $u$ is a palindrome, the two words
are $uv01v^Ru$ and $uv10v^Ru$ in some order, and $\pi(x)=2n-|u|$.
\end{conjecture}

We have corrected the last equation. It is printed as $\pi(x)=n+|u|$ in \cite{TS}, and as $\pi(x)=2n-|v|$ with the longest
palindromic prefix $u$ of $uv$ in the thesis of Tan \cite[Chapter 4]{Tan}. But the words $01101110$ and $01110110$ with
$n=4$, $u=0$ and $v=11$ have the least period $7=2n-|u|$, while the printed formulas give $5$ and $6$. The thesis also asks for
a formula for $T_2(2n,n)$.

\subsection{What was known}

A \emph{Sturmian word} is an infinite word that has exactly $m+1$ factors of length $m$ for every $m\ge0$. So it has two
letters $c$ and $d$, and for every $m$ exactly one of its factors $s$ of length $m$ is \emph{right special}, which means that
$sc$ and $sd$ are factors too. Two words that contain every word of length at most $n$ equally often are called
\emph{$n$-abelian equivalent}.

\begin{theorem}[Karhum\"aki, Saarela and Zamboni {\cite[Lemma 2.3 and Theorem 2.6]{KSZ}}]\label{thm:KSZ}
Two different words $x$ and $y$ of length $2n$ contain every word of length at most $n$ equally often if and only if there
are different letters $c$ and $d$ and a right special factor $s$ of length $n-1$ of a Sturmian word $\omega$ with the letters
$c$ and $d$ such that $x=scds^R$ and $y=sdcs^R$. In this case $x$ and $y$ are factors of $\omega$. For the condition it is
enough that $x$ and $y$ have the same first $n-1$ letters and contain every word of length $n$ equally often.
\end{theorem}

This is the core of Conjecture~\ref{conj:TS}, and it was there first: the preprint \cite{KSZ} is from January 2013 and the
preprint \cite{TS} from April 2013. Both even have the same example, $010110$ and $011010$ for $n=3$, but we have not found a
paper that connects them. What is missing is the step from sets to numbers of occurrences and the statement on periods and
roots. This note adds both and determines the number $T_q(2n,n)$.

\subsection{Results}

\begin{theorem}\label{thm:main}
Let $n\ge1$, and let $x$ and $y$ be different words of length $2n$ over any alphabet with $F_n(x)=F_n(y)$.
\begin{enumerate}
\item[(a)] We have $\pi(x)=\pi(y)$, and $x$ and $y$ are root-conjugate.
\item[(b)] If $\pi(x)>n+1$, then $x=scds^R$ and $y=sdcs^R=x^R$, where $c$ and $d$ are different letters and $s$ is a right
special factor of length $n-1$ of a Sturmian word with the letters $c$ and $d$. Let $u$ be the longest palindromic prefix of
$s$, and let $s=uv$. Then $u$ and $v$ are not empty, and
\[
  x=uvcdv^Ru,\qquad y=uvdcv^Ru,\qquad \pi(x)=2n-|u|.
\]
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:number}
For all $n\ge1$ and $q\ge1$ we have
\[
  T_q(2n,n)=q^{2n}-\sum_{k=1}^{n+1}(k-1)\,L_q(k)-q(q-1)\,c(n),
\]
where $c(n)=\frac12\bigl(\varphi(1)+\varphi(2)+\cdots+\varphi(n)-\varphi(n+1)\bigr)$ and $\varphi$ is Euler's function.
\end{theorem}

For two letters Theorem~\ref{thm:main} contains Conjecture~\ref{conj:TS}. The last term in Theorem~\ref{thm:number}, which has
no counterpart in \eqref{eq:TS}, counts the pairs in Theorem~\ref{thm:main}~(b). For $q=2$ and $n\le8$ the values in
Table~\ref{tab:values} are those of \cite[Example 20]{TS}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
$n$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9\\
\midrule
$c(n)$ & 0 & 0 & 1 & 1 & 4 & 3 & 7 & 8 & 12\\
$T_2(2n,n)$ & 3 & 11 & 48 & 216 & 933 & 3899 & 15969 & 64671 & 260380\\
$T_3(2n,n)$ & 6 & 62 & 650 & 6290 & 58180 & 528706 & 4774540 & 43020814 & 387341638\\
\bottomrule
\end{tabular}
\medskip
\caption{The number of sets of factors of length $n$ of the words of length $2n$.}
\label{tab:values}
\end{table}

\section{Proof of Theorem~\ref{thm:main}}

\subsection{Tools and notation}

By the theorem of Fine and Wilf \cite{FW} a word of length at least $p+m-\gcd(p,m)$ with the periods $p$ and $m$ also has
the period $\gcd(p,m)$. Moreover, if a word has the period $m$, and a factor of length at least $m$ of it has a period $g$
that divides $m$, then the whole word has the period $g$.

\begin{lemma}\label{lem:root}
If $x$ is a nonempty factor of a Sturmian word, then its root is conjugate to the reversal of its root.
\end{lemma}

\begin{proof}
The root of $x$ is conjugate to a standard word \cite{LL}, and standard words are conjugate to their reversals \cite{LM}. The
two facts are combined in the same way in \cite[proof of Theorem 2]{FSS}.
\end{proof}

Now let $x$ and $y$ be different words of length $2n$ with $F_n(x)=F_n(y)$, and let $F$ be this set. For $1\le i\le n+1$ let
$W_i$ be the factor of length $n$ that begins at place $i$ of $x$, and for $1\le i\le n+2$ let $V_i$ be the factor of
length $n-1$ that begins there. We regard the words in $F$ as the edges of a directed graph $G$: the edge $w\in F$ leads
from the prefix to the suffix of length $n-1$ of $w$, and these words are the vertices. So $W_i$ leads from $V_i$ to
$V_{i+1}$, and $x$ is a walk with $n+1$ steps in $G$ that begins in $V_1$, ends in $V_{n+2}$ and uses every edge. In the same
way $y$ is a walk with $n+1$ steps in $G$ that uses every edge.

\subsection{First case: a repeated factor}

Let $p$ be the least distance of two places at which the same factor of length $n$ begins in $x$, say $W_i=W_{i+p}$. The factor
of $x$ from the beginning of this $W_i$ to the end of this $W_{i+p}$ has the length $n+p$ and the period $p$. It has no smaller
period $p'$, because this would give $W_i=W_{i+p'}$. Let $Z$ be the longest factor of $x$ that contains it and has the period
$p$. Then $|Z|\ge n+p$, and $p\le n$.

We claim that $V_k=V_l$ holds for $k<l$ if and only if both lie in $Z$ and $p$ divides $l-k$. One direction is clear. For the
other one let $V_k=V_l$ and $m=l-k$. The factor $U$ of $x$ from the beginning of this $V_k$ to the end of this $V_l$ has the
length $n-1+m$ and the period $m$. Since $|Z|+|U|\ge2n+p+m-1$, it has at least $p+m-1$ places in common with $Z$. So the
common part has the period $g=\gcd(p,m)$, and then $Z$ and $U$ have it too. As $p$ is the least period of a factor of $Z$, we
get $g=p$. So $p$ divides $m$, the union of $Z$ and $U$ has the period $p$, and $U$ lies in $Z$ because $Z$ is the longest
factor of its kind.

There are at least $p+2$ factors $V_k$ in $Z$. By the claim they form a cycle with $p$ vertices, and all other $V_k$ are
different from each other and from these. So $G$ consists of a cycle, a path from $V_1$ to it, and a path from it to $V_{n+2}$.
If the first path has positive length, then no edge leads to $V_1$, and $y$ begins in $V_1$ like $x$. If the second path has
positive length, then no edge leaves $V_{n+2}$, and $y$ ends there like $x$. A walk in $G$ is determined by its number of steps
and by its first vertex if the second path has length $0$, by its last vertex if the first path has length $0$, and by both in
any case. So $y=x$, a contradiction, unless both paths have length $0$.

Therefore $Z=x$, $\pi(x)=p\le n$, and $G$ is a cycle with $p$ edges. Let $z$ be the root of $x$. The walk $y$ also goes around
this cycle, so $y$ is a factor of the infinite word $zzz\cdots$. It has the period $p$ but no smaller period $p'$, because then
it would have at most $p'$ different factors of length $n$, and it has $p$. So $\pi(y)=p$, and the root of $y$ is a factor of
length $p$ of $zzz\cdots$, that is, a conjugate of $z$. This proves the theorem in the first case.

\subsection{Second case: no repeated factor}

Now $W_1,\dots,W_{n+1}$ are pairwise different, so $F$ has $n+1$ elements. All of them are factors of $y$, and a factor of
length $n$ begins at only $n+1$ places of $y$. So $y$ contains every word in $F$ exactly once, like $x$. This is the step from
sets to numbers. Moreover $\pi(x)\ge n+1$, because a period $p\le n$ of $x$ gives $W_1=W_{1+p}$, and $\pi(y)\ge n+1$ for the
same reason.

Both walks use every edge of $G$ exactly once. If such a walk ends where it begins, then at every vertex as many edges begin as
end. If not, then its first vertex is the only one at which more edges begin than end. So either both walks end where they
begin, or they begin in the same vertex and do not end there.

If both walks end where they begin, then $n+1$ is a period of $x$ and of $y$, so $\pi(x)=\pi(y)=n+1$. Let $z$ be the root of
$x$, let $W_i$ be the word with which $y$ begins, and let $x'$ be the factor of length $2n$ of $zzz\cdots$ that begins at place
$i$. The factors of length $n$ of $x'$ are $W_i,\dots,W_{n+1},W_1,\dots,W_{i-1}$. So $x'$ and $y$ both begin with $W_i$ and
contain every word of length $n$ equally often. They are equal, because the two words in Theorem~\ref{thm:KSZ} have different
letters at place $n$. So the root of $y$ is a factor of length $n+1$ of $zzz\cdots$, that is, a conjugate of $z$.

If both walks begin in the same vertex and do not end there, then $n+1$ is not a period of $x$, so $\pi(x)>n+1$. By
Theorem~\ref{thm:KSZ} we have
\begin{equation}\label{eq:form}
  x=scds^R,\qquad y=sdcs^R
\end{equation}
with $c$, $d$ and $s$ as in that theorem, and $x$ is a factor of a Sturmian word. So $y=x^R$, and both words have the same
least period $P$. The root of $y$ is the reversal of the suffix of length $P$ of $x$, and this suffix is conjugate to the root
of $x$, because $P$ is a period of $x$. So by Lemma~\ref{lem:root} the roots of $x$ and $y$ are conjugate, and (a) is proved.

\subsection{The form of the words}

Let $\pi(x)>n+1$. Then we are in the last situation, so \eqref{eq:form} holds. Moreover $n\ge2$ because of $\pi(x)\le2n$. A
\emph{border} of $x$ is a word $b$ with $0<|b|<2n$ that is both a prefix and a suffix of $x$. The lengths of the borders are
the numbers $2n-p$, where $p<2n$ is a period of $x$. So all borders have at most $n-2$ letters. A word $b$ with at most $n-1$
letters is a prefix of $x$ if and only if it is a prefix of $s$, and a suffix of $x$ if and only if $b^R$ is a prefix of $s$.
So the borders of $x$ with at most $n-1$ letters are the nonempty palindromic prefixes of $s$. In particular $s$, which has
$n-1$ letters, is not a palindrome, and its longest palindromic prefix $u$ is the longest border of $x$. This gives
$\pi(x)=2n-|u|$. Let $s=uv$. Then $u$ is not empty, because the first letter of $s$ is a palindrome, and $v$ is not empty,
because $s$ is not a palindrome. Since $s^R=v^Ru$, the words in \eqref{eq:form} have the form in (b). This completes the proof
of Theorem~\ref{thm:main}.

\section{The number of sets}

\begin{proof}[Proof of Theorem~\ref{thm:number}]
We put two words of length $2n$ over the alphabet into the same class if they have the same set $F_n$. Then $T_q(2n,n)$ is
$q^{2n}$ minus the sum of $|C|-1$ over all classes $C$. By Theorem~\ref{thm:main} (a) the words in a class have the same least
period.

\emph{Least period $k\le n+1$.} Let $z$ be the root of a word in such a class. Then $z$ is primitive, that is, not a power of
a shorter word, and it has $k$ different conjugates $z'$. The prefixes of length $2n$ of the words $z'z'z'\cdots$ have the same
set $F_n$, because their factors of length $n$ begin at $n+1\ge k$ consecutive places of $z'z'z'\cdots$. So by
Theorem~\ref{thm:main} (a) the class consists of these $k$ words. Conversely, every primitive word $z$ of length $k\le n+1$ is
the root of the prefix of length $2n$ of $zzz\cdots$: a smaller period $k'$ would satisfy $k+k'-1\le2n$, so $\gcd(k,k')$ would
be a period too, and $z$ would not be primitive. So there are $L_q(k)$ such classes, one for every Lyndon word of length $k$.

\emph{Least period greater than $n+1$.} By Theorem~\ref{thm:main} (b) such a class has at most two words, and if it has two,
they are $scds^R$ and $sdcs^R$, where $s$ is right special and not a palindrome. Conversely, let $s$ be a right special factor
of length $n-1$ of a Sturmian word with the letters $c$ and $d$, and not a palindrome. By Theorem~\ref{thm:KSZ} the words
$x=scds^R$ and $y=sdcs^R$ have the same set $F_n$. Let $k$ be their least period. We have $k\ne n+1$, because $s\ne s^R$. If
$k\le n$, then the roots of $x$ and $y$ agree except possibly in the last letter, because $x$ and $y$ both begin with $s$. As
the roots are conjugate, they contain every letter equally often. So they are equal, and $x=y$, a contradiction. Hence
$k>n+1$. The class determines $s$ and the set $\{c,d\}$. So there are $\frac12q(q-1)(R-R')$ such classes with two words, where
$R$ is the number of right special factors of length $n-1$ of the Sturmian words with two given letters, and $R'$ is the number
of palindromes among them.

De Luca and Mignosi \cite{LM} proved $R=\varphi(1)+\cdots+\varphi(n)$ and $R'=\varphi(n+1)$, see also
\cite[Chapter 2]{Lothaire}. This completes the proof. The first formula holds because the right special factors of length $n-1$
of two Sturmian words with the letters $0$ and $1$ are equal if and only if no fraction with a denominator of at most $n$ lies
between the frequencies of the letter $1$ in these words, and such fractions cut the interval from $0$ to $1$ into
$\varphi(1)+\cdots+\varphi(n)$ parts. The palindromes among the right special factors are the central words, and $\varphi(n+1)$
central words have the length $n-1$.
\end{proof}

\begin{remark}\label{rem:pairs}
The number $c(n)$ is also the number of pairs of coprime positive integers $a<b\le n$ with $a+b\ge n+2$. Indeed, for every
$b\ge2$ there are $\varphi(b)$ coprime pairs $a<b$, and for every $m\ge3$ there are $\frac12\varphi(m)$ coprime pairs $a<b$ with
$a+b=m$. So for $n\ge2$ the number of pairs is $\sum_{b=2}^n\varphi(b)-\frac12\sum_{m=3}^{n+1}\varphi(m)$, and this is $c(n)$
because of $\varphi(1)=\varphi(2)=1$.
\end{remark}

\begin{remark}\label{rem:vectors}
Chang, Chrisnata, Ezerman and Kiah \cite{CCEK} put two words of length $t$ into the same class if they contain every word of
length $n$ equally often. For $n\le t<2n$ they found $q^t-\sum_k(k-1)L_q(k)$ classes, where $k$ runs through the divisors of
$t-n+1$. For $t=2n$ there are $q^{2n}-\sum_{k\mid n+1}(k-1)L_q(k)-q(q-1)c(n)$ classes. Indeed, the pairs in
Theorem~\ref{thm:main} (b) stay together by Theorem~\ref{thm:KSZ}. The $k$ words with the same set $F_n$ and the least period
$k\le n+1$ go $n+1$ steps around the same closed walk with $k$ different edges, each from another place. They stay together if
$k$ divides $n+1$. Otherwise no two of them do, because every word uses exactly its first $r$ edges once more than the others,
where $r$ is the remainder of $n+1$ modulo $k$.
\end{remark}

\section{An example}

Let $n=4$ and $q=2$. There are $\varphi(1)+\varphi(2)+\varphi(3)+\varphi(4)=6$ right special factors $s$ of length $3$,
namely $000$, $111$, $010$, $101$, $011$ and $100$. The first $\varphi(5)=4$ of them are palindromes and give words with
least period $5$, like $00001000$ and $00010000$. The other two give the pairs in Theorem~\ref{thm:main} (b),
\[
  01101110,\ 01110110\quad(u=0,\ v=11)\qquad\text{and}\qquad 10001001,\ 10010001\quad(u=1,\ v=00),
\]
with the least period $8-|u|=7$. Since there are $2$, $1$, $2$, $3$ and $6$ Lyndon words of the lengths $1,\dots,5$, the $256$
words of length $8$ have $256-(1\cdot1+2\cdot2+3\cdot3+4\cdot6)-2=216$ different sets $F_4$.

Figure~\ref{fig:graph} shows the graph $G$ for the first pair. The walk $x$ goes from $011$ to $110$, over $101$ back to $011$,
and over $111$ to $110$. The walk $y$ goes from $011$ over $111$ to $110$, over $101$ back to $011$, and to $110$. The first
return to $011$ takes $3$ steps for $x$ and $4$ steps for $y$, and $(3,4)$ is the only pair in Remark~\ref{rem:pairs}. The
roots $0110111$ and $0111011$ are conjugate.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[vertex/.style={draw,rounded corners,inner sep=4pt}]
\node[vertex] (s) at (0,0) {$011$};
\node[vertex] (t) at (6,0) {$110$};
\node[vertex] (e) at (3,1) {$111$};
\node[vertex] (f) at (3,-1) {$101$};
\draw[->] (s) -- node[above] {$0110$} (t);
\draw[->] (s) -- node[above left] {$0111$} (e);
\draw[->] (e) -- node[above right] {$1110$} (t);
\draw[->] (t) -- node[below right] {$1101$} (f);
\draw[->] (f) -- node[below left] {$1011$} (s);
\end{tikzpicture}
\caption{The graph $G$ for the words $x=01101110$ and $y=01110110$.}
\label{fig:graph}
\end{figure}

\section{Programs}

Two Python programs without shared code accompany this paper as ancillary files. The proofs do not use them. The first
one, \file{verify.py}, knows only the definitions. It confirms both theorems and Remark~\ref{rem:vectors} on all words of length
$2n$ for $q=2$ and $n\le9$, for $q=3$ and $n\le5$, for $q=4$ and $n\le4$, and for $q\in\{5,6\}$ and $n\le3$. The second one,
\file{second\_check.py}, finds the words with the same set by a search in $G$ and follows the steps of the proof for small $n$.
It tests Lemma~\ref{lem:root} for all factors of Sturmian words with at most $25$ letters, and the words $scds^R$ and $sdcs^R$
for all right special $s$ of length $n-1$ with $n\le40$ or $n\in\{60,80,100\}$. In these cases the least periods greater than
$n+1$ are the sums $a+b$ of the pairs in Remark~\ref{rem:pairs}, each for two words $s$.

\section{Open question}

Is there a formula for $T_q(2n+1,n)$? As we have seen, words with the same set can then have different least periods. For $q=2$
and $n=1,2,\dots,7$ the numbers are $3$, $12$, $72$, $391$, $1795$, $7709$ and $31789$ \cite[Example 20]{TS}.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}